\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\eps}{\varepsilon}
\title{Finite-window recovery and optimal sampling of tail identification intervals in a regenerative model}
\author{Yin Haining\\\small ORCID: \href{https://orcid.org/0009-0002-0767-5417}{0009-0002-0767-5417}}
\date{4 January 2027 (preprint)}
\input{glyphtounicode}
\pdfglyphtounicode{A}{0041}
\pdfglyphtounicode{B}{0042}
\pdfglyphtounicode{C}{0043}
\pdfglyphtounicode{D}{0044}
\pdfglyphtounicode{Delta}{2206}
\pdfglyphtounicode{E}{0045}
\pdfglyphtounicode{F}{0046}
\pdfglyphtounicode{G}{0047}
\pdfglyphtounicode{H}{0048}
\pdfglyphtounicode{I}{0049}
\pdfglyphtounicode{J}{004A}
\pdfglyphtounicode{K}{004B}
\pdfglyphtounicode{L}{004C}
\pdfglyphtounicode{M}{004D}
\pdfglyphtounicode{N}{004E}
\pdfglyphtounicode{O}{004F}
\pdfglyphtounicode{Omega}{2126}
\pdfglyphtounicode{P}{0050}
\pdfglyphtounicode{Q}{0051}
\pdfglyphtounicode{R}{0052}
\pdfglyphtounicode{S}{0053}
\pdfglyphtounicode{T}{0054}
\pdfglyphtounicode{Theta}{0398}
\pdfglyphtounicode{U}{0055}
\pdfglyphtounicode{V}{0056}
\pdfglyphtounicode{W}{0057}
\pdfglyphtounicode{X}{0058}
\pdfglyphtounicode{Y}{0059}
\pdfglyphtounicode{Z}{005A}
\pdfglyphtounicode{a}{0061}
\pdfglyphtounicode{alpha}{03B1}
\pdfglyphtounicode{arrowdown}{2193}
\pdfglyphtounicode{arrowright}{2192}
\pdfglyphtounicode{asteriskmath}{2217}
\pdfglyphtounicode{b}{0062}
\pdfglyphtounicode{bar}{007C}
\pdfglyphtounicode{bardbl}{2225}
\pdfglyphtounicode{bracketleft}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B FE04}
\pdfglyphtounicode{bracketright}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D FE04}
\pdfglyphtounicode{c}{0063}
\pdfglyphtounicode{colon}{003A}
\pdfglyphtounicode{comma}{002C}
\pdfglyphtounicode{d}{0064}
\pdfglyphtounicode{delta}{03B4}
\pdfglyphtounicode{e}{0065}
\pdfglyphtounicode{eight}{0038}
\pdfglyphtounicode{element}{2208}
\pdfglyphtounicode{endash}{2013}
\pdfglyphtounicode{epsilon}{03B5}
\pdfglyphtounicode{equal}{003D}
\pdfglyphtounicode{eta}{03B7}
\pdfglyphtounicode{exclam}{0021}
\pdfglyphtounicode{f}{0066}
\pdfglyphtounicode{ff}{0066 0066}
\pdfglyphtounicode{ffi}{0066 0066 0069}
\pdfglyphtounicode{fi}{0066 0069}
\pdfglyphtounicode{five}{0035}
\pdfglyphtounicode{four}{0034}
\pdfglyphtounicode{g}{0067}
\pdfglyphtounicode{gamma}{03B3}
\pdfglyphtounicode{greater}{003E}
\pdfglyphtounicode{greaterequal}{2265}
\pdfglyphtounicode{h}{0068}
\pdfglyphtounicode{hatwide}{02C6 FE01}
\pdfglyphtounicode{hyphen}{002D}
\pdfglyphtounicode{i}{0069}
\pdfglyphtounicode{infinity}{221E}
\pdfglyphtounicode{integraldisplay}{222B FE02}
\pdfglyphtounicode{integraltext}{222B FE01}
\pdfglyphtounicode{j}{006A}
\pdfglyphtounicode{k}{006B}
\pdfglyphtounicode{l}{006C}
\pdfglyphtounicode{lambda}{03BB}
\pdfglyphtounicode{less}{003C}
\pdfglyphtounicode{lessequal}{2264}
\pdfglyphtounicode{lscript}{2113}
\pdfglyphtounicode{m}{006D}
\pdfglyphtounicode{minus}{2212}
\pdfglyphtounicode{mu}{00B5}
\pdfglyphtounicode{n}{006E}
\pdfglyphtounicode{nine}{0039}
\pdfglyphtounicode{o}{006F}
\pdfglyphtounicode{odieresis}{00F6}
\pdfglyphtounicode{one}{0031}
\pdfglyphtounicode{p}{0070}
\pdfglyphtounicode{parenleft}{0028}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenright}{0029}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{period}{002E}
\pdfglyphtounicode{periodcentered}{00B7}
\pdfglyphtounicode{phi}{03D5}
\pdfglyphtounicode{phi1}{03C6}
\pdfglyphtounicode{pi}{03C0}
\pdfglyphtounicode{plus}{002B}
\pdfglyphtounicode{plusminus}{00B1}
\pdfglyphtounicode{prime}{2032}
\pdfglyphtounicode{propersubset}{2282}
\pdfglyphtounicode{psi}{03C8}
\pdfglyphtounicode{q}{0071}
\pdfglyphtounicode{r}{0072}
\pdfglyphtounicode{radical}{221A}
\pdfglyphtounicode{radicalBig}{221A FE02}
\pdfglyphtounicode{radicalbig}{221A FE01}
\pdfglyphtounicode{rho}{03C1}
\pdfglyphtounicode{s}{0073}
\pdfglyphtounicode{semicolon}{003B}
\pdfglyphtounicode{seven}{0037}
\pdfglyphtounicode{sigma}{03C3}
\pdfglyphtounicode{similar}{223C}
\pdfglyphtounicode{six}{0036}
\pdfglyphtounicode{slash}{002F}
\pdfglyphtounicode{summationdisplay}{2211 FE02}
\pdfglyphtounicode{summationtext}{2211 FE01}
\pdfglyphtounicode{t}{0074}
\pdfglyphtounicode{three}{0033}
\pdfglyphtounicode{tildewide}{02DC FE01}
\pdfglyphtounicode{two}{0032}
\pdfglyphtounicode{u}{0075}
\pdfglyphtounicode{v}{0076}
\pdfglyphtounicode{vextenddouble}{20E6}
\pdfglyphtounicode{vextendsingle}{20D3}
\pdfglyphtounicode{w}{0077}
\pdfglyphtounicode{x}{0078}
\pdfglyphtounicode{y}{0079}
\pdfglyphtounicode{z}{007A}
\pdfglyphtounicode{zero}{0030}
\pdfglyphtounicode{zeta}{03B6}
\hypersetup{pdfauthor={Yin Haining}}
\begin{document}
\maketitle
\begin{abstract}
We study an alternating regenerative process with exponential active holding times, known exponential return branches, and one unknown return law of bounded density, compact support, and fixed mean. Its stationary conditional active-time record determines the unknown distribution function exactly on the observation window, but admits exact equal-mean aliases beyond it. We derive the sharp pointwise identification interval for every tail value and prove a uniform fourth-root modulus with respect to deterministic observation error; an explicit positive family shows that the exponent cannot be improved in general. The window distribution has the usual square-root recovery rate. We realize matching finite-sample lower bounds inside the actual regenerative model, retaining positivity, normalization, and the prescribed mean. For tail identification intervals, an almost uniform design with one additional query near the window endpoint attains error $O(n^{-1}+\delta^{1/4})$. At one fixed nondegenerate parameter tuple this rate is minimax optimal among deterministic adaptive designs. Randomized adaptive designs for window recovery have rate $\Theta(n^{-1}+\sqrt\delta)$. The tail statements concern the range of compatible values, not identification of the actual tail distribution.
\end{abstract}

\section{Model, objectives, and relation to prior work}
An active state $S$ is left through competing independent exponential clocks. Known rates $a_j\ge0$, $1\le j\le k$, initiate inactive excursions with exponential return rates $g_j>0$. A further clock of rate $\lambda>0$ initiates an excursion of duration with unknown distribution function $F$. Every return regenerates at $S$, and there are no other transitions. Put
\[
 a=\lambda+\sum_j a_j,\qquad 0<T<R.
\]
The unknown law is absolutely continuous on $[0,R]$, with density $0\le f\le M$, total mass one, and known mean $\mu$. Denote this class by $\mathcal F$. Unless stated otherwise we assume strict feasibility:
\begin{equation}\label{eq:feasible}
 MR>1,\qquad \frac1{2M}<\mu<R-\frac1{2M}.
\end{equation}
We observe the stationary active fraction $\pi$ and the conditional record
\[
 p_F(t)=\Pr(S\text{ at }t\mid S\text{ at }0\text{ in stationarity}),
 \qquad 0\le t\le T.
\]
The continuum error model is a record $y$ satisfying
$\sup_{[0,T]}|y-p_F|\le\delta$. The sampling model gives finitely many values of a fixed oracle with the same bound. There is no independent stochastic observation noise. All constants below may depend on the fixed model parameters, and rates are asserted as $\delta\downarrow0$ and sample counts tend to infinity.

For an exact record define $\mathcal I_F(x)$ to be the closed interval with endpoints
\begin{equation}\label{eq:target}
 \inf_{\widetilde F\in\mathcal F:\,p_{\widetilde F}|_{[0,T]}=p_F|_{[0,T]}}\widetilde F(x),
 \qquad
 \sup_{\widetilde F\in\mathcal F:\,p_{\widetilde F}|_{[0,T]}=p_F|_{[0,T]}}\widetilde F(x).
\end{equation}
This is a pointwise identification interval; a different law can attain each extremum. Our tail loss is $\sup_{x\in[T,R]}d_H(\widehat{\mathcal I}(x),\mathcal I_F(x))$, where $d_H$ is Hausdorff distance between intervals. The window loss is the uniform error in $F$ on $[0,T]$, or on a specified nondegenerate closed subinterval.

Alternating renewal models with multiple off states are established objects; Hu, Pozdnyakov and Yan~\cite{HPY} derive forward occupation-time distributions. Stable numerical differentiation, its square-root rate, and two-point optimality arguments are classical~\cite{Ramm,HR}. Moment problems with an upper density bound have a general literature~\cite{Lasserre}. Our proofs specialize these tools to the conditional regenerative record, and explicitly realize indistinguishable observations by admissible equal-mean laws. Neither the renewal formalism nor the square-root differentiation rate is presented as new. The closed tail interval, its response to observation error, and the endpoint sampling design are the principal objects of the present analysis. The public \texttt{literature-note.txt} records the versions compared and the unresolved full-text access gap for Pitts--Politis~\cite{PP}; this manuscript does not assert exhaustive global priority.

\section{The conditional kernel and exact window recovery}
For functions $u,v$ on the positive half-line write
$(u*v)(t)=\int_0^t u(t-s)v(s)\dd s$. If $G$ is a probability distribution, write
$(\mathrm dG*u)(t)=\int_{[0,t]}u(t-s)\mathrm dG(s)$; these conventions are distinct.

\begin{lemma}[Physical conditional equation]\label{lem:kernel}
Let $G$ be the law of an inactive excursion, so
\[
 \mathrm dG=\frac1a\left(\sum_j a_j\,\mathrm d\mathrm{Exp}(g_j)+\lambda\,\mathrm dF\right).
\]
Then
\begin{align}
 p_F&=e^{-a\cdot}+(ae^{-a\cdot})*(\mathrm dG*p_F),\label{eq:renewal}\\
 \widehat p_F(z)&=\left(z+a-\sum_j\frac{a_jg_j}{z+g_j}-\lambda\widetilde F(z)\right)^{-1},\quad z>0,\label{eq:laplace}\\
 \pi&=\left(1+\sum_j a_j/g_j+\lambda\mu\right)^{-1}.\label{eq:pi}
\end{align}
Here $\widehat p$ is the Lebesgue Laplace transform and $\widetilde F(z)=\int e^{-zt}\mathrm dF(t)$. Put
\[
 K(t)=\sum_j a_j(1-e^{-g_jt}),\qquad A_F(t)=-a+K(t)+\lambda F(t).
\]
On $[0,T]$ one has
\begin{equation}\label{eq:volterra}
 p_F=1+A_F*p_F,\qquad p_F'=A_F+A_F*p_F',
\end{equation}
$-a\le A_F\le0$, $|p_F'|\le a$, and
\begin{equation}\label{eq:B}
 p_F\in W^{2,\infty}[0,T],\qquad
 \norm{p_F''}_\infty\le B:=2a^2+\sum_j a_jg_j+\lambda M.
\end{equation}
\end{lemma}
\begin{proof}
Conditioning on activity at a stationary time does not make that time a renewal epoch. However, exponential memorylessness makes the remaining active lifetime exponential of rate $a$, independent of the exit mark. After the inactive excursion the process regenerates. First-step conditioning gives \eqref{eq:renewal}, and its Laplace transform gives \eqref{eq:laplace}. Renewal reward applied to one active dwell and one inactive excursion gives \eqref{eq:pi}.
Differentiating the exponential convolution gives $p_F'=-ap_F+a(\mathrm dG*p_F)$ and $p_F(0)=1$. Both $p_F$ and $\mathrm dG*p_F$ lie between zero and one, whence $|p_F'|\le a$. Integration gives the first identity in \eqref{eq:volterra}, with $aG(t)=K(t)+\lambda F(t)$; differentiation of convolution using $p_F(0)=1$ gives the second identity. The excursion density is
$g_G(t)=(\sum_j a_jg_je^{-g_jt}+\lambda f(t))/a$.
In weak derivatives,
$p_F''=-ap_F'+ag_G(t)+a(g_G*p_F')(t)$.
The bound $\int_0^Tg_G\le1$ proves \eqref{eq:B}. All identities are causal and hold without smoothness of $f$.
\end{proof}

\begin{lemma}[Observable primitive]\label{lem:primitive}
For $F_1,F_2\in\mathcal F$ put $w=p_1-p_2$, $H=F_1-F_2$, and $J(t)=\int_0^t H(s)\dd s$. Then
\begin{equation}\label{eq:J}
 w=A_1*w+\lambda(J+J*p_2'),\qquad
 \norm{J}_\infty\le C_0\norm w_\infty,
 \quad C_0=\frac{(1+aT)e^{aT}}\lambda.
\end{equation}
For sufficiently small $\norm w_\infty$,
\begin{equation}\label{eq:windowbound}
 \norm H_\infty\le2\sqrt{MC_0\norm w_\infty}.
\end{equation}
\end{lemma}
\begin{proof}
Subtracting \eqref{eq:volterra} gives $w=A_1*w+\lambda H*p_2$. Integration by parts, using $J(0)=0$ and $p_2(0)=1$, gives $H*p_2=J+J*p_2'$. Isolating $J$ and applying Gronwall yields \eqref{eq:J}. Since $|f_1-f_2|\le M$, $H$ is $M$-Lipschitz. At any $t\in[0,T]$ choose a forward or backward interval of length $h\le T/2$ wholly inside the window. Comparison with its average gives
\[
 |H(t)|\le\frac{2\norm J_\infty}{h}+\frac{Mh}{2}.
\]
Take $h=2\sqrt{C_0\norm w_\infty/M}$ when this is at most $T/2$.
\end{proof}

\begin{theorem}[Window identification and sharp continuum error]\label{thm:window}
Two laws in $\mathcal F$ have the same record on $[0,T]$ if and only if they have the same CDF there. With continuum error at most $\delta$, window recovery has minimax order $\Theta(\sqrt\delta)$. The lower bound holds on any fixed nondegenerate closed subinterval of $[0,T]$. There exist distinct, strictly positive, equal-mean laws with exactly the same window record and stationary fraction, differing only after $T$.
\end{theorem}
\begin{proof}
An identical record implies $J=0$ by \eqref{eq:J}, hence $H=0$ by continuity. The converse is causal Volterra uniqueness. Choose any admissible law whose record is within $\delta$ of the measured record. Such a law exists, since the true law is feasible; its record differs from the true one by at most $2\delta$. Equation \eqref{eq:windowbound} gives the explicit upper bound $2\sqrt{2MC_0\delta}$.

We give genuine probability laws for both lower bounds. Under \eqref{eq:feasible} there is a baseline $f_0$ with fixed slack $\eta\le f_0\le M-\eta$. Indeed mix a small constant density component $\alpha/R$ with the left and right packed probability densities $M\mathbf1_{[0,1/M]}$ and $M\mathbf1_{[R-1/M,R]}$. A coefficient strictly between zero and one matches the prescribed mean when $\alpha>0$ is small. The slack can be taken as $\min(\alpha/R,\alpha(M-1/R))>0$.

Let $\phi(v)=v(1-|v|)$ for $|v|\le1$, zero elsewhere. It is odd, $\norm{\phi'}_\infty=1$, $\norm\phi_\infty=1/4$, $\int|\phi|=1/3$, and $\int\phi=0$. For fixed $0<b\le\eta/2$ set
\begin{equation}\label{eq:noisealias}
 f_\pm(t)=f_0(t)\pm b\phi'((t-x)/h).
\end{equation}
Choose $h$ small so the perturbation lies in the chosen interval. Its integral is zero, and its first moment is $-bh^2\int\phi=0$. Thus both densities have exactly the same mass and mean and remain strictly inside the cap. Their CDF difference satisfies
\[
 H=2bh\phi((t-x)/h),\quad \norm H_\infty=bh/2,
 \quad\norm H_{L^1}=2bh^2/3.
\]
Subtraction of the physical equations also yields
\begin{equation}\label{eq:forwardL1}
 \norm{p_+-p_-}_\infty\le\lambda e^{aT}\norm H_{L^1}.
\end{equation}
With $x\in(0,T)$ and $h=\sqrt{3\delta/(\lambda b e^{aT})}$, the midpoint of the two records is within $\delta$ of both. Any estimator has worst error at least $bh/4$. If instead $x\in(T,R)$, the prefix CDFs coincide exactly and the same construction gives exact tail aliases. Formula \eqref{eq:pi} shows that $\pi$ does not distinguish either pair.
\end{proof}

\begin{remark}
The bounds in \eqref{eq:feasible} are the strict interior of the feasible mean interval for a capped density. At its endpoints a packed law is forced, and when $MR=1$ the uniform law is forced. Nonuniqueness and minimax lower bounds are not asserted for these degenerate singleton classes.
\end{remark}

\section{Sharp tail intervals and their stability}
For a fixed exact record define
\[
 L=R-T,\qquad m=1-F(T),\qquad
 s=\mu-T+\int_0^T F(t)\dd t.
\]
The unknown translated tail density $\rho(v)=f(T+v)$ has mass $m$ and moment $s$. Feasibility is equivalent to
\begin{equation}\label{eq:tailfeasible}
 0\le m\le ML,\qquad \frac{m^2}{2M}\le s\le Lm-\frac{m^2}{2M}.
\end{equation}

\begin{theorem}[Exact pointwise identification interval]\label{thm:interval}
For $0\le y\le L$ put
\begin{gather*}
 a_y=\max(0,m-M(L-y)),\quad b_y=\min(m,My),\\
 d_-=s-m^2/(2M),\qquad d_+=Lm-m^2/(2M)-s,\\
 Q_y=\frac{-(My-m)+\sqrt{(My-m)^2+4Md_-}}2,\\
 P_y=\frac{-(M(L-y)-m)+\sqrt{(M(L-y)-m)^2+4Md_+}}2.
\end{gather*}
Then
\begin{equation}\label{eq:interval}
 \mathcal I_F(T+y)=
 [\,1-m+\max(a_y,m-Q_y),\quad1-m+\min(b_y,P_y)\,].
\end{equation}
Both extrema are attained in $\mathcal F$. If compatible tails are required to be strictly between zero and $M$, and such a compatible tail exists, the same endpoints are sharp infimum and supremum.
\end{theorem}
\begin{proof}
A density capped by $M$, of mass $v$ on $[c,d]$, has first moment between $cv+v^2/(2M)$ and $dv-v^2/(2M)$. To prove the lower bound compare with $M\mathbf1_{[c,c+v/M]}$: the integral of $(t-c-v/M)$ times the density difference is nonnegative. Equality of masses gives the moment inequality. Right packing gives the upper bound. Mixtures attain every intermediate moment, which also proves \eqref{eq:tailfeasible}.

Let $u=\int_0^y\rho$ and $q=m-u$. Mass feasibility is $a_y\le u\le b_y$. At a fixed such $u$, the exactly attainable moment interval is
\[
 \left[\frac{u^2}{2M}+yq+\frac{q^2}{2M},\quad
 yu-\frac{u^2}{2M}+Lq-\frac{q^2}{2M}\right].
\]
The endpoints use packed densities separately on $[0,y]$ and $[y,L]$, and mixing them preserves $u$. The lower moment condition is equivalent to $q^2+(My-m)q\le Md_-$; the upper is equivalent to $u^2+(M(L-y)-m)u\le Md_+$. The negative roots are nonpositive, so these inequalities give precisely $q\le Q_y$ and $u\le P_y$. Finally $F(T+y)=1-m+u$. Strict positivity, when imposed, follows by mixing an extremizer with any strictly compatible tail and letting its weight tend to zero. This changes neither prefix nor moment.
\end{proof}

\begin{theorem}[Fourth-root stability; scope of sharpness]\label{thm:fourth}
From a continuum record of error at most $\delta$, the interval function \eqref{eq:interval} can be estimated with loss $O(\delta^{1/4})$. If the true residual gaps $d_-,d_+$ are bounded below by a fixed positive number, the loss is $O(\sqrt\delta)$. At the fixed parameters
\begin{equation}\label{eq:example}
 T=1,\ R=3,\ M=1,\ \mu=7/8,\ \lambda=1,\ a_1=2,\ g_1=3,
\end{equation}
the general fourth-root upper has a matching lower bound, even for positive densities with fixed slack on the prefix. Their tail slack may tend to zero. No fourth-root lower is claimed at every parameter tuple or under a fixed full-tail margin.
\end{theorem}
\begin{proof}
For two compatible laws whose records are within $2\delta$, Lemma~\ref{lem:primitive} gives
\begin{equation}\label{eq:msnoise}
 |m_1-m_2|=O(\sqrt\delta),\qquad |s_1-s_2|=O(\delta).
\end{equation}
The second estimate uses the known-mean cancellation $s_1-s_2=J(T)$. The radicands in \eqref{eq:interval} differ uniformly by $O(\sqrt\delta)$ and are nonnegative. Apply $|\sqrt u-\sqrt v|\le\sqrt{|u-v|}$ and the Lipschitz property of minimum and maximum. Selecting any compatible law gives the upper bound. If both true gaps have a fixed positive lower bound, nearby gaps do too, and the square roots are Lipschitz instead.

For the lower bound at \eqref{eq:example}, start with
\[
 f_B=\tfrac12\mathbf1_{[0,1]}+\mathbf1_{[1,3/2]}.
\]
Its residual parameters are $m_B=1/2$, $s_B=1/8$, $d_{-,B}=0$, and its lower endpoint at $x=3/2$ is one. For small $e>0$ change the prefix density by $\tfrac14\mathbf1_{[1-4e,1]}$. The new prefix CDF difference has integral $2e^2$, so prescribe the tail moments
\[
 m_1=1/2-e,\qquad s_1=1/8+2e^2.
\]
They satisfy \eqref{eq:tailfeasible}; a mixture of left and right packed tails gives an actual equal-mean law. At $y=1/2$ the clamp is inactive and its lower endpoint is $1-Q$, where
\[
 Q=\frac{-e+\sqrt{2e+7e^2}}2\sim\sqrt{e/2}.
\]
Equation \eqref{eq:forwardL1} bounds the record difference by $2\exp(3)e^2$.

To make the actual laws strictly positive, use the common density
\begin{equation}\label{eq:fstar}
 f_* =\frac1{30}+\frac{61}{80}\mathbf1_{[0,1]}
                   +\frac{11}{80}\mathbf1_{[2,3]}\quad\text{on }[0,3].
\end{equation}
It has mass one, mean $7/8$, and lies strictly between zero and one. Replace each of the two laws by its mixture with $f_*$ of weight $e^2$. The prefix difference scales by $1-e^2$, so \eqref{eq:forwardL1} still applies; this argument does not presume linearity of $p_F$ in $F$. Each interval endpoint changes by $O(e)$, by the radical bound, while the separating gap is of order $\sqrt e$. Put $e=c\sqrt\delta$, with $c$ sufficiently small. The common midpoint record is a valid observation for both laws, and the interval loss is at least half their separation. Their stationary fractions are both $24/61$.
\end{proof}

\begin{remark}
If every compatible tail is constrained by a specified uniform bound $\eta\le\rho\le M-\eta$ with $0<\eta<M/2$, the identification interval itself changes. Subtract $\eta$, apply Theorem~\ref{thm:interval} with cap $M-2\eta$, mass $m-\eta L$ and moment $s-\eta L^2/2$, and add $\eta y$ to the left-tail mass. A fixed margin for the actual law, used only to bound its residual gaps, is a different assumption.
\end{remark}

\section{Finite grids and realizable aliases}
Consider a grid $0=t_0<t_1<\cdots<t_n=T$ with maximum gap $h$, observations of error at most $\delta$, and the exact free value $p_F(0)=1$.

\begin{theorem}[Window recovery on a grid]\label{thm:grid}
For sufficiently small $h,\delta$, the window minimax error is $\Theta(h+\sqrt\delta)$, with constants independent of the grid arrangement. A specified smaller observation target uses gaps inside that target for the mesh lower bound. The lower bounds are realizable in a fixed uniformly slack subclass of $\mathcal F$.
\end{theorem}
\begin{proof}[Proof of the upper bound]
Let $P$ be the linear interpolant of the data. Lemma~\ref{lem:kernel} gives
\[
 \norm{P-p_F}_\infty\le\eps:=\delta+Bh^2/8.
\]
Take forward or backward differences over length $r=2\sqrt{\eps/B}\le T/2$, wholly inside the window, producing a bounded measurable $v$. Then
\[
 \norm{v-p_F'}_\infty\le 2\eps/r+Br/2=2\sqrt{B\eps}=:\sigma,
 \qquad |v|\le V:=a+\sigma.
\]
Define
\begin{equation}\label{eq:inverse}
 \widehat A=\sum_{j\ge1}(-1)^{j-1}v^{*j}.
\end{equation}
The $j$th term is bounded by $V^jt^{j-1}/(j-1)!$, so the series converges uniformly and solves $\widehat A=v-\widehat A*v$. Subtract the exact identity in \eqref{eq:volterra} to obtain
\[
 \widehat A-A=(v-p')-A*(v-p')-(\widehat A-A)*v.
\]
Gronwall yields $\norm{\widehat A-A}_\infty\le(1+aT)e^{VT}\sigma$. Thus $(\widehat A+a-K)/\lambda$ estimates $F$ at the stated rate. If an admissible-law output is desired, minimize its sup-window distance to the raw estimate over the compact class $\mathcal F$; this loses at most a factor two. Compactness follows from the Lipschitz bound, the endpoint values and the continuous mean constraint. No differentiation of noisy data is required.
\end{proof}

\begin{lemma}[Local physical realization]\label{lem:range}
Fix a globally slack baseline $f_0$. For every sufficiently small interval $[u,u+h]\subset[0,T]$, there is $F_1\in\mathcal F$, with a fixed positive slack, such that
\[
 p_1=p_0+\gamma h^2\psi((\cdot-u)/h)\quad\text{on }[0,T],\qquad
 \norm{F_1-F_0}_{[u,u+h]}\ge c h,
\]
where $\psi(v)=v^3(1-v)^3$ on $[0,1]$ and zero elsewhere, and $\gamma,c>0$ do not depend on placement or $h$.
\end{lemma}
\begin{proof}
Write $\zeta=\gamma h^2\psi((\cdot-u)/h)$, $q=p_0+\zeta$, and solve
$A_1=q'-A_1*q'$ by the factorially convergent series \eqref{eq:inverse}. Since $q'\in W^{1,\infty}$, so is $A_1$, and $A_1(0)=-a$. The difference $\Delta=A_1-A_0$ satisfies
\begin{equation}\label{eq:range}
 \Delta=\zeta'-A_0*\zeta'-\Delta*q',\qquad
 \norm\Delta_\infty\le C\gamma h.
\end{equation}
Differentiating by moving the derivative to the first factors, with $\Delta(0)=0$, gives
\[
 \Delta'=\zeta''-A_0(0)\zeta'-A_0'*\zeta'-\Delta'*q',
 \qquad \norm{\Delta'}_\infty\le C\gamma.
\]
Small fixed $\gamma$ therefore makes $f_1=f_0+\Delta'/\lambda$ a valid slack prefix density. Causality gives $\Delta=0$ before $u$, and within the bump the convolutions in \eqref{eq:range} are $O(\gamma h^2)$. At $u+h/4$, $\psi'(1/4)=27/512$, so the prefix CDF difference $\Delta/\lambda$ is at least $c h$.

The prefix mass change is $Q=\Delta(T)/\lambda$, and its raw first-moment change is
$H=(T\Delta(T)-\int_0^T\Delta)/\lambda$; both are $O(\gamma h)$. Choose two fixed disjoint tail intervals, with normalized indicator densities $\varphi_1,\varphi_2$ of distinct means $x_1,x_2$. Solve
\[
 b_1+b_2=-Q,\qquad x_1b_1+x_2b_2=-H.
\]
Their coefficients are $O(\gamma h)$, so adding $b_1\varphi_1+b_2\varphi_2$ to the baseline tail preserves its slack for small $h$ and gives exact total mass and mean. The resulting global law has kernel $A_1$ on the window. Integrating $q'=A_1+A_1*q'$ shows $q=1+A_1*q$; Volterra uniqueness proves that $q$ is its actual physical record, not merely an arbitrary smooth perturbation.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:grid}]
Use Lemma~\ref{lem:range} in a maximum gap. The two records agree exactly at every grid node, while their window CDFs differ by $c h$. The noise pair \eqref{eq:noisealias} gives a separate lower bound $c\sqrt\delta$. The maximum of these two rates is equivalent to their sum.
\end{proof}

\begin{theorem}[Randomized adaptive window queries]\label{thm:random}
For any fixed nondegenerate closed interval $I\subset[0,T]$, algorithms making at most $n$ adaptive queries satisfy
\[
 \inf_{\mathcal A}\sup_{F,y}\E_{\mathcal A}
       \norm{\widehat F-F}_{I}
       =\Theta_I(n^{-1}+\sqrt\delta).
\]
The supremum uses fixed admissible laws and fixed bounded-error oracles, independently of the random seed. Algorithms and oracles are taken measurable so the displayed expectation is defined. The lower bound already uses continuous oracles. There is also a fixed law and oracle for which loss at least $c_I(n^{-1}+\sqrt\delta)$ has probability at least $1/4$.
\end{theorem}
\begin{proof}
The uniform grid and Theorem~\ref{thm:grid} give the upper bound. For exact observations partition $I$ into $2n$ equal intervals and apply Lemma~\ref{lem:range} separately to each, producing laws $F_j$ against the same baseline. Each record perturbation vanishes outside its open interval, and the CDF separation is at least $d=c_I/n$.
Fix a random seed and run the algorithm on the baseline. It visits at most $n$ of the open intervals. If interval $j$ is unvisited, induction on adaptive queries and stopping shows that the run on $p_j$ has exactly the same transcript and output. Choose $J$ uniformly among $2n$ intervals, independently of the seed. The miss probability is at least $1/2$; on a miss, losses satisfy $L_0+L_J\ge d$. Hence
\[
 \E L_0+\frac1{2n}\sum_j\E L_j\ge d/2.
\]
A preselected member of this finite family has expected loss at least $d/4$. Also
$\Pr(L_0\ge d/2)+(2n)^{-1}\sum_j\Pr(L_j\ge d/2)\ge1/2$,
giving the fixed-law probability bound $1/4$. No law is selected after seeing the seed.
For the noise term put the pair \eqref{eq:noisealias} inside $I$ and use the same oracle $y=(p_++p_-)/2$ for both. Their transcripts coincide for every seed. The expected and probability lower bounds follow by the same two-point inequality. Taking the larger of the two lower bounds gives the sum rate and its constant-probability form.
\end{proof}

\section{Optimal deterministic sampling for tail intervals}
An endpoint-sensitive design improves the rate obtained by directly inserting the full-window error into \eqref{eq:interval}.

\begin{theorem}[Tail design and deterministic optimality]\label{thm:design}
Use $n-1$ equally spaced paid points including $T$, the free origin, and one additional point $T-r$, where $r=\max(T/n^2,c\sqrt\delta)$ for fixed $c>0$. For large $n$ and small $\delta$, interval loss is
\begin{equation}\label{eq:tailrate}
 O(n^{-1}+\delta^{1/4}).
\end{equation}
If the true residual gaps have a fixed positive lower bound, the upper improves to $O(n^{-2}+\sqrt\delta)$. At \eqref{eq:example}, over the broad capped-density class with prefix slack (including positive laws whose tail margin can shrink), \eqref{eq:tailrate} has a matching minimax lower bound among all deterministic adaptive algorithms with at most $n$ queries. Randomized adaptive tail optimality and a matching lower bound under fixed residual margins are not asserted.
\end{theorem}
\begin{proof}[Upper bound]
Select a law compatible with all observations. For any two compatible laws let $w=p_1-p_2$, $H=F_1-F_2$, $J=\int_0^\cdot H$. The grid interpolation bound gives
\[
 \norm w_\infty=O(\eps),\quad \norm J_\infty=O(\eps),
 \qquad \eps=\delta+n^{-2}.
\]
In \eqref{eq:J}, the two convolution derivatives are
$A_1(0)w+A_1'*w$ and $p_2'(0)J+J*p_2''$, uniformly $O(\eps)$. Subtract that identity at $T$ and $T-r$. Since $|w|\le2\delta$ at both queried points,
\[
 \left|\frac{J(T)-J(T-r)}r\right|
 \le C(\delta/r+\eps).
\]
The $M$-Lipschitz function $H$ differs from its last-interval average by at most $Mr/2$. Consequently
\begin{equation}\label{eq:designmoments}
 |m_1-m_2|=O(\sqrt\delta+n^{-2}),\qquad
 |s_1-s_2|=O(\delta+n^{-2}).
\end{equation}
Apply the radical estimate from Theorem~\ref{thm:fourth}. A fixed residual margin replaces its half-Hölder bound by a Lipschitz one.
\end{proof}

\begin{proof}[Deterministic lower bound]
Work at \eqref{eq:example}. For each $n$ take the baseline
$f_0=(1-n^{-4})f_B+n^{-4}f_*$, with $f_B,f_*$ defined above.
It is globally strictly positive and has uniform prefix slack. Write its tail parameters as $m_0,s_0,d_{-,0}$. Then
\[
 m_0=1/2+O(n^{-4}),\quad d_{-,0}=O(n^{-4}),
 \quad d_{+,0}\ge c>0.
\]
Its prefix kernel is
\[
 A_0(t)=-3+2(1-e^{-3t})+b_n t,
 \qquad b_n=1/2+71n^{-4}/240.
\]
Choose a small fixed $\ell<T/2$. Partition $[T-\ell,T]$ into $2n$ equal intervals of length $h=\ell/(2n)$. Run any deterministic adaptive algorithm on $p_0$. At least $n$ open cells are unvisited. On all unvisited cells put
\[
 w(t)=\gamma h^2\sum_j\psi((t-u_j)/h).
\]
Then $w,w',w''$ vanish at joins, $w\ge0$, the transcript on $q=p_0+w$ is unchanged, and
\begin{equation}\label{eq:Z}
 Z:=\int_0^T w(t)\dd t=\Theta(n^{-2}),\quad
 \norm{w'}_\infty\le C\gamma h,\quad
 \norm{w''}_\infty\le C\gamma,
\end{equation}
because $\int_0^1\psi=1/140$. Solve $A_1=q'-A_1*q'$. The estimates of Lemma~\ref{lem:range}, which depend on supremum norms rather than the number of bumps, give $\norm{(A_1-A_0)'}_\infty\le C\gamma$. For small fixed $\gamma$ the prefix density remains strictly inside the cap.

It remains to prove a feasible tail and a separating interval endpoint; the baseline tail margin cannot support an arbitrary correction. In the unitized convolution algebra the exact resolvent identity gives
\begin{equation}\label{eq:resolvent}
 \Delta:=A_1-A_0=w'+\mathcal R*w',\qquad
 \mathcal R=-A_0-A_1+A_0*A_1.
\end{equation}
Indeed $(I+C_{p_i'})^{-1}=I-C_{A_i}$ follows from \eqref{eq:volterra}. Since the perturbation starts after $T-\ell>\ell$, causality gives $A_1=A_0$ on $[0,\ell]$. On the relevant convolution lags we therefore have exactly
$\mathcal R=\mathcal R_0=-2A_0+A_0*A_0$.
Using $w(0)=w(T)=w'(T)=0$, integrate \eqref{eq:resolvent} and integrate by parts to obtain
\[
 \int_0^T\Delta=(\mathcal R_0*w)(T),\qquad
 \Delta(T)=(\mathcal R_0'*w)(T).
\]
Here $\lambda=M=1$, so the required tail moments are
$m_1=m_0-\Delta(T)$ and $s_1=s_0+\int_0^T\Delta$. It follows exactly that
\begin{equation}\label{eq:gapchange}
 d_{-,1}-d_{-,0}=
 ((\mathcal R_0+m_0\mathcal R_0')*w)(T)-\Delta(T)^2/2.
\end{equation}
At zero lag, $\mathcal R_0(0)=6$ and $\mathcal R_0'(0)=-3-2b_n\to-4$; hence
$\mathcal R_0(0)+m_0\mathcal R_0'(0)\to4>0$.
Choose $\ell$ small so this sum is at least two on $[0,\ell]$, uniformly for large $n$. Also $|\Delta(T)|+|\int_0^T\Delta|\le CZ$. Equations \eqref{eq:Z}--\eqref{eq:gapchange} then imply
\[
 d_{-,1}\ge c n^{-2},\quad d_{-,1}=O(n^{-2}),\quad
 |m_1-m_0|=O(n^{-2}),\quad d_{+,1}\ge c'>0.
\]
Thus the new moments are strictly feasible. To construct a positive capped tail, mix a small amount of the constant density $m_1/L$ with a convex combination of the left and right packed mass-$m_1$ tails. A sufficiently small mixing weight leaves the adjusted moment strictly between the packed extremes. This gives exactly $m_1,s_1$, strict positivity and strict upper cap; its slack need not be independent of $n$. The resulting full law has mass one, mean $\mu$, and actual record $q$ by Volterra uniqueness.

At $x=3/2$ the lower endpoints for both laws are $1-Q_i$, where
\[
 Q_i=\frac{m_i-1/2+\sqrt{(1/2-m_i)^2+4d_{-,i}}}2.
\]
The other clamp is inactive for large $n$. We have $Q_0=O(n^{-2})$ and $Q_1\ge c/n$. Identical deterministic transcripts therefore force error at least $c/(2n)$ for one of these fixed laws. Selecting the alternative after the deterministic baseline path is legitimate; no random seed is involved. The continuum pair in Theorem~\ref{thm:fourth} gives the separate $\Omega(\delta^{1/4})$ bound at these same parameters for every deterministic adaptive design. Combining the two completes the proof.
\end{proof}

\section{Scope and reproducibility}
The window theorems hold at every fixed strictly feasible parameter tuple. The general tail upper bounds hold throughout the capped-density class; the two tail optimality lower bounds are demonstrated at \eqref{eq:example}. A pointwise interval identifies possible values rather than a simultaneously realizable confidence band or the actual tail. The continuum and finite-query observation models are stated separately. The randomized theorem concerns window recovery only; it does not establish randomized tail-design optimality.

The public source archive contains separately labelled program, data and literature-note listings in \texttt{reproduction.tex}. Run \texttt{python anc/extract.py} to restore and hash-check the files, then \texttt{python reproduction/checks.py}. The extracted \texttt{README.txt} gives dependencies and comparison instructions. Numerical checks illustrate the exact moment formulas, positive aliases and endpoint sampling calculation; they are not substitutes for the proofs. Internal AI-assisted manuscript reviews are not external human peer review. No hardware, error-correction, multi-site independence, or Erlang optimality conclusion is drawn.

\section*{AI disclosure and license}
AI tools were used for mathematical development, drafting, literature
comparison and review of fixed manuscripts. OpenAI Codex assisted with
preparation and checking of this submission. The text was primarily
AI-generated. The author reports that the contribution has not yet been
personally checked and understood. AI-assisted reviews and finite checks
are not human peer review or full Lean formalization.
This article and its accompanying scholarly material are distributed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.
\end{document}